\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={A one-point capacity-clock characterization of three-dimensional loop-erased Brownian motion},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{A one-point capacity-clock characterization of three-dimensional
loop-erased Brownian motion}
\author{requirebuzz}
\date{}

\begin{document}
\maketitle

\section{Abstract}\label{abstract}

We characterize the three-dimensional loop-erased random walk scaling
limit in the unit ball and in full space by a capacity-clock rule at a
single observation point at a time. The rule uses only the escape
probability from the current slit and the diagonal loss of the killed
Green kernel. Its diagonal identities force a rank-one evolution for the
full Green operator. A one-point martingale then recovers the Brownian
occupation Laplace functional after independent loop decoration, giving
uniqueness through the published Brownian recovery characterization.
Existence follows from the nearest-neighbor lattice equations:
supermartingale crossing bounds provide strong time compactness and
prevent a quadratic defect in the limit. In the ball, a Whitney-shell
argument proves finite absorption, a Gaussian upper tail for the
terminal capacity, and convergence of the entire discrete capacity
clock.

\section{Definitions and theorem}\label{definitions-and-theorem}

Let \(D\) be the open unit ball in \(\mathbb R^3\) or all of
\(\mathbb R^3\). Brownian motion has generator \(\Delta/2\), lifetime
\(\zeta\) at exit from \(D\) (infinite in the second case), and Green
function \(G=G_D\); free-space normalization is \(1/(2\pi |x-y|)\).
Capacity is relative to this Green function, so that the equilibrium
measure of an interior compactum has mass equal to its capacity. Use
simple continuous oriented curves from 0 to a single first exit on the
sphere, or proper simple curves from 0 to infinity. Assume zero volume
and use the strict capacity clock \(t=\operatorname{cap}_D(K_t)\) for
the trace so far, up to terminal time \(T\); freeze the curve and trace
thereafter if \(T\) is finite. In the whole space require \(T=\infty\).
In the ball the theorem holds even if the candidate class allows
\(T=\infty\) with convergence to the endpoint; the unique law actually
has \(T<\infty\) a.s. The boundary point is ignored as a killing set.
Write \(K_\infty\) for the completed trace. Use the usual augmentation
of the curve filtration.

For \(x\) off the trace set

\[
h_t(x)=P_x(\zeta\le T_{K_t}),\quad G_t=G_{D\setminus K_t},\quad R_t(x,y)=G(x,y)-G_t(x,y),\quad R_t(x)=R_t(x,x).
\]

Here the event in the whole space is never hitting \(K_t\). The finite
diagonal means the continuous extension of the difference, not
subtraction of infinities:
\(R_t(x,y)=E_x[1_{\{T_{K_t}<\zeta\}}G(B_{T_{K_t}},y)]\). Set
\(r_t(x)=-\partial_t h_t(x)\) using backward differences where the
derivative exists and zero otherwise. The initial singleton is polar.

\textbf{Theorem.} The scaling limit of 3D LERW is the unique such curve
law with the following two properties for Lebesgue-a.e. fixed \(x\),
almost surely:

\[
h_t(x)=1-\int_0^t r_s(x)\,ds,\qquad R_t(x)=\int_0^t r_s(x)^2\,ds. \tag{A}
\]

\[
Y_t(x)=R_t(x)+h_t(x)r_t(x)\quad\text{has a true martingale version starting at }G(0,x). \tag{B}
\]

In (A) the identities hold at all times. In (B) equality of the formula
and the version is required only almost everywhere in time, but the
martingale itself is defined at all times, including after absorption.
At freeze the formula reduces to \(R_T\). No conditional law at infinity
or initial tip convention is stipulated. Below, we also derive the
rank-one Green equation, a normalized tip interpretation, and the
Laplace functional of the future loop occupation. In the ball the
lifetime has a Gaussian upper tail, \(\mathbb P(T>s)\le C e^{-cs^2}\)
for large \(s\), and the discrete lifetimes converge jointly with the
capacity-parametrized paths. The existence proof uses the cubic lattice;
uniqueness has no lattice assumption.

\section{Off-diagonal rigidity from one-point
data}\label{off-diagonal-rigidity-from-one-point-data}

Use the Dirichlet Hilbert space with energy
\(\mathcal E(f,f)=\frac12\int|\nabla f|^2\) and Dirichlet boundary at
the outer boundary or infinity. Write \(e_t=1-h_t\) before absorption.
Its energy is \(t\). Denote by \(P_t\) the orthogonal projection onto
functions vanishing quasi-everywhere on \(K_t\). The standard Dirichlet
principle gives \(G_tf=P_tGf\) for smooth compactly supported \(f\), and
\(e_t\) is orthogonal to this subspace. Thus \(e_b-e_a\) lies in the
range of \(P_a-P_b\) for \(a<b<T\), with squared energy \(b-a\), by
nesting and \(e_t=1\) quasi-everywhere on \(K_t\). Cauchy--Schwarz gives

\[
\left(\int f(h_a-h_b)\right)^2 \le (b-a)\langle f,(G_a-G_b)f\rangle.
\]

Take smooth approximations of any real linear combination of point
masses at finitely many points off the completed trace, using continuity
of the kernel difference there. For two points \(x,y\) satisfying (A),
sum the resulting positive-semidefinite inequalities over a refining
equal partition. The outer products of the increments divided by lengths
sum to the integral of the outer products of \((r_s(x),r_s(y))\):
conditional averages on refining time intervals converge strongly in
\(L^2\). The resulting positive-semidefinite remainder has both
diagonals zero by (A); its cross element is zero. Consequently

\[
R_t(x,y)=\int_0^t r_s(x)r_s(y)\,ds. \tag{C}
\]

The argument is pathwise on the good spatial set of full measure, not a
choice of a separate random exception for each interval. At finite
absorption take increasing limits. Indeed \(h_t,R_t\) are continuous at
finite times off the whole trace, including first arrival at the outer
boundary: a new piece of diameter tending to zero contributes at most
the probability to hit a small ball, and for \(R\) multiply by a bound
on \(G(\cdot,y)\) on that piece by the strong Markov property. At
infinite terminal time the terminal limits instead follow by monotone
convergence of the hitting events: any hit in \(D\) of the completed
trace is a hit of some finite prefix. For positivity, Alexander duality
shows that a compact arc does not separate \(\mathbb R^3\); the sphere
joined to an arc at a single endpoint has the same degree-two cohomology
as the sphere, so its inside slit complement is also connected. In the
ball a boundary ball away from the sole boundary endpoint is accessible,
with positive probability along a tube avoiding the slit. In the whole
space at finite capacity time the arc is compact, and Brownian motion
can first reach a sufficiently remote ball along such a tube and then
avoid the compact set forever with positive probability. Thus
\(h_t(x)>0\) at every finite time off the completed trace, including
after a finite absorption.

\section{Change of potential and normalization at the
tip}\label{change-of-potential-and-normalization-at-the-tip}

Fix \(0\le V\in C_c^\infty(D)\) and set

\[
h_t^V(x)=E_x[1_{\{\zeta\le T_{K_t}\}}\exp(-\int_0^\zeta V(B_s)ds)] .
\]

As \(t\) increases, \(h_t^V\) decreases, more slowly than \(h_t\) in the
sense of increments. The Markov property and expansion of the
exponential from its last end give \(h_t-h_t^V=G_t(Vh_t^V)\). On \(L^2\)
of a fixed bounded region containing the support define

\[
U_t=\sqrt V G_t\sqrt V,\quad b_t=\sqrt V h_t,\quad u_t=\sqrt V r_t,\quad c_t=(I+U_t)^{-1}b_t=\sqrt V h_t^V.
\]

The operators \(U_t\) are bounded, nonnegative and Hilbert--Schmidt,
since the square of the free Green singularity is locally integrable. By
(A),(B) and Tonelli, \(\int_0^H\|u_s\|^2ds=\int V R_H<\infty\) almost
surely for all finite \(H\): the expectation of the right side is
bounded by \(\int VG(0,\cdot)\) using a deterministic later time where
(B) holds. By (C), \(U_0-U_t\) is absolutely continuous in trace norm.
Therefore a.e.

\[
\dot b_t=-u_t,\quad \dot U_t=-u_t\otimes u_t,\quad q_t=1-\langle c_t,u_t\rangle,\quad \dot c_t=-q_t(I+U_t)^{-1}u_t. \tag{D}
\]

Here \(q\) is intrinsic to the past. It is a normalized harmonic
response, not a presumed ordinary boundary value. Indeed let \(\mu_b\)
denote equilibrium measure of \(K_b\) for \(a<b<T\). Its restriction off
\(K_a\) satisfies \(G_a\mu_b=h_a-h_b\) by stopping the equilibrium
potential at \(K_a\) (polar exceptional sets are harmless). Symmetry
gives \(\int h_a\,d\mu_b=b-a\). Hence

\[
1-\frac{\int V h_a^V(h_a-h_b)\,dx}{b-a}
=\frac{\int h_a^V\,d\mu_b}{\int h_a\,d\mu_b}\in[0,1]. \tag{E}
\]

Values on \(K_a\) are zero quasi-everywhere. This is a weighted average
of \(h_a^V/h_a\) on the added slit. Its difference from the interval
mean of \(q\) is bounded by
\(\int V(h_a-h_b)^2/(b-a)\le\int_a^b\|u_s\|^2ds\). Both forward and
backward shrinking intervals thus give \(q_t\) at every Lebesgue point
before termination, with no choice of ambient mollifier; after freeze
\(q=1\). In particular \(0\le q\le 1\). At \(a=0\), \(\mu_b/b\) tends
weakly to unit mass at 0, and \(h_0^V\) is continuous. Hence the time
average of \(q\) near 0 tends to \(h_0^V(0)\).

\section{All soft probes from the one-point
martingales}\label{all-soft-probes-from-the-one-point-martingales}

For one good \(x\), write \(M\) for the martingale in (B) and
\(\rho=(M-R)/h\). This is a càdlàg nonnegative version in the time-a.e.
sense of \(r\). Product differentiation using (A) gives \(d\rho=dM/h\):
the terms \(-\rho^2/h\) and \(+\rho^2/h\) cancel. Localize where \(h\)
is bounded away from zero. Thus

\[
N_t(x)=h_t^V(x)\rho_t(x)+\int_0^t (-\dot h_s^V(x))\rho_s(x)\,ds
\]

is a local martingale. Since \(0\le-\dot h^V\le r\) a.e.,
\(0\le N\le h\rho+R=M\). Domination on each finite interval proves it is
a true martingale. Versions may be selected jointly measurably by
right-hand time averages of the original \(Y\) formula and limits, since
a càdlàg version recovers these limits at every time. Accordingly one
may integrate with weight \(V\) by conditional Fubini. By (D), the
resulting true martingale equals a.e. in time

\[
1-q_t+\int_0^t q_s\,dL_s,\qquad L_t=\int_0^t\langle u_s,(I+U_s)^{-1}u_s\rangle\,ds.
\]

This identity supplies a càdlàg version of \(q\), in \([0,1]\) by right
continuity, with initial value \(h_0^V(0)\) by (E). Integration by parts
shows that \(e^{-L_t}q_t\) is a bounded martingale. Moreover
\(\int_0^\infty(1-q_t)dt\le\int V(x)dx\), by (A) and \(h_t^V\le1\). The
Cesàro average of \(e^{-L_t}q_t\) therefore tends to \(e^{-L_\infty}\);
this is also its martingale limit. In particular

\[
E[e^{-L_\infty}\mid\mathcal F_t]=e^{-L_t}q_t,\qquad E e^{-L_\infty}=E_0 e^{-\int_0^\zeta V(B_s)ds}. \tag{F}
\]

\section{Recovering Brownian occupation and the curve
law}\label{recovering-brownian-occupation-and-the-curve-law}

Let \(m_D\) be standard unrooted Brownian loop measure, the projection
of the duration-\(v\) rooted bridge measure \(p_v^D(x,x)\,dx\,dv/v\)
times the normalized bridge law. A bridge is killed upon leaving \(D\).
We claim

\[
L_t=\int 1_{\{\ell\cap K_t\ne\varnothing\}}(1-e^{-\int_\ell V})\,dm_D(\ell). \tag{G}
\]

Write \(1-e^{-w}=\int_0^1 w e^{-\lambda w}d\lambda\). By cyclic
rerooting and Tonelli the right side becomes the integral in \(\lambda\)
of \(\int V(x)(G^{\lambda V}-G_t^{\lambda V})(x,x)\,dx\), with the
difference taken inside the heat integral. Superscripts indicate
Feynman--Kac killing; strong Markov makes this kernel difference finite
and continuous off the trace, including across the diagonal. It is the
diagonal integral of the positive trace class operator

\[
U_0(I+\lambda U_0)^{-1}-U_t(I+\lambda U_t)^{-1}
=\int_0^t w_s\otimes w_s\,ds,\quad w_s=(I+\lambda U_s)^{-1}u_s.
\]

Indeed the Green resolvent identity gives the left side and
differentiating gives the right. Equality of trace and diagonal integral
follows by compressing first to compact subsets off the trace (Mercer's
trace identity, or piecewise constant orthogonal projections and
continuity), then exhausting the full-measure complement. Finally
\(\int_0^1(I+\lambda U_s)^{-2} d\lambda=(I+U_s)^{-1}\) by the spectral
theorem, proving (G). Monotone convergence also gives (G) at infinity:
loops lie inside the domain and cannot touch just the outer endpoint.

For an independent Poisson soup of intensity \(m_D\), sum the occupation
measures of loops meeting \(K_\infty\). By (F),(G) this random measure
has the Brownian occupation law. Laplace functionals on smooth
nonnegative compactly supported potentials determine the law; local
finiteness follows as well by taking small multiples of functions equal
to one on any fixed compact set.

To justify recovery of the whole set, not just the loops, every open
ball meeting the interior trace contains a compact subarc of positive
capacity, by strict capacity increase and subadditivity. Such a
compactum \(A\) is hit by infinite loop mass inside the ball. Here are
details. Cover \(A\) by grid cubes of side \(r\) for small \(r\), and
put \(A_j=A\cap Q_j\) with closed cubes. From any point of \(Q_j\), the
probability of ever hitting \(A_j\) is at least
\(c\operatorname{cap}_{\mathbb R^3}(A_j)/r\) by the free equilibrium
potential. The part after time \(Mr^2\) is at most
\(C\operatorname{cap}_{\mathbb R^3}(A_j)/(\sqrt M r)\) by Gaussian
convolution; the part after exiting a concentric cube of side \(Nr\) is
bounded by \(C\operatorname{cap}_{\mathbb R^3}(A_j)/(Nr)\). Fix \(M,N\)
large in this order. For duration between \(2Mr^2\) and \(3Mr^2\), roots
in \(Q_j\), the killed heat kernel back from a hit before \(Mr^2\) in
the enlarged cube is at least \(c_{M,N}r^{-3}\) by scaling and
compactness. Integrate \(dx\,dv/v\) to get loop mass at least
\(c'\operatorname{cap}_{\mathbb R^3}(A_j)/r\). Roots overlap only
boundedly, enlarged cubes are inside the given ball, and the capacities
sum to at least \(\operatorname{cap}_{\mathbb R^3}(A)>0\) (relative and
free polarity coincide in the interior). This proves divergence.

A countable basis now shows that the closure of the support of the soup
occupation contains all of the arc; it equals the closed decoration
including the arc. Take closure also at the sphere or infinity, as
appropriate. The Brownian occupation has closed support equal to the
closed Brownian range by continuity. Thus
\href{https://arxiv.org/pdf/2612.24071}{Cai--Croydon--Li--Shiraishi,
Theorem B and Lemma 7.1} give equality with the LERW limit in law.
Simplicity, orientation and capacity time fix the parametrization. This
proves uniqueness.

\section{Exact discrete equations}\label{exact-discrete-equations}

On \(\delta\mathbb Z^3\), \(\delta=1/m\), consider the ordinary
chronological LERW of simple random walk killed at the first exterior
vertex, or the transient infinite LERW. Write \(v_i\) for retained
vertices, \(\mathcal F_i\) for the revealed prefix through \(v_i\), and
\(K_i=\{v_0,\ldots,v_{i-1}\}\) \textbf{excluding} the current tip. Set
\(a=\delta^2/3\), \(\alpha=a/\delta^3\). Let \(g_i\) equal \(\alpha\)
times the Green visit matrix killed on \(K_i\) and the exterior; \(h_i\)
is the probability of exit/escape without hitting \(K_i\). Extend the
killed Green matrix and \(h_i\) by zero on \(K_i\); the escape value on
the exterior is one. Write \(C_i\) for discrete capacity of \(K_i\),
i.e.~equilibrium mass for \(g_0\). Until the walk ends define

\[
r_i(x)=\frac{g_i(x,v_i)}{h_i(v_i)},\quad R_i(x)=g_0(x,x)-g_i(x,x),\quad d_i=C_{i+1}-C_i.
\]

The denominator is positive because an escaping continuation exists.
Single point sweeping and the Schur complement give

\[
d_i=\frac{h_i(v_i)^2}{g_i(v_i,v_i)},\quad h_i(x)-h_{i+1}(x)=r_i(x)d_i,\quad g_i(x,y)-g_{i+1}(x,y)=r_i(x)r_i(y)d_i. \tag{H}
\]

Indeed the hitting probability of \(v_i\) before prior killing is
\(g_i(x,v_i)/g_i(v_i,v_i)\), and the residual equilibrium charge needed
at \(v_i\) is \(h_i(v_i)/g_i(v_i,v_i)\). Its pairing with \(h_i\) gives
the mass change, as in (E). Thus \(d_i\le 1/\alpha=3\delta\). A finite
walk freezes at exit with \(r=0\); for infinite walks capacity diverges
since arbitrarily many mutually far apart retained vertices have
capacity growing without bound by the energy test on their uniform
measure.

The next vertex has conditional distribution proportional to
\(p(v_i,y)h_{i+1}(y)\) by last exit from \(v_i\). Its normalizer is
\(h_i(v_i)\alpha/g_i(v_i,v_i)\): there are \(g_i(v_i,v_i)/\alpha\)
expected trials before killing. For \(x\ne v_i\), last exit also gives
\(\sum_y p(v_i,y)g_{i+1}(y,x)=\alpha g_i(v_i,x)/g_i(v_i,v_i)\). Hence

\[
E[r_{i+1}(x)\mid\mathcal F_i]=r_i(x)1_{\{x\ne v_i\}},\qquad Y_i(x)=R_i(x)+h_i(x)r_i(x)\text{ is a martingale}. \tag{I}
\]

The second assertion follows from (H), since \(h_{i+1}(v_i)=0\). In
particular \(r_i(x)\) is itself a nonnegative supermartingale. For later
uniform integrability, \(Y_i(x)\) is exactly the conditional expected
occupation density \(\alpha E[\#\{k<\zeta:S_k=x\}\mid\mathcal F_i]\) of
the underlying walk. To see this, each previously erased return stack at
\(v_j\), \(j<i\), has law proportional to the path weights of all
\(v_j\)-to-\(v_j\) walks avoiding \(K_j\), including length zero; the
final departing step counts the retained visit. Counting visits
including the endpoint of this stack, splitting there and dividing by
its total weight gives density \(g_j(v_j,x)g_j(x,v_j)/g_j(v_j,v_j)\),
summing to \(R_i\). The remaining future is walk from \(v_i\)
conditioned on escape from \(K_i\), giving \(h_i r_i\). Factorization
follows by concatenating stacks followed by the prescribed jumps and
future, each stack avoiding earlier vertices exactly as required by
chronological loop erasure.

\section{Hitting convergence and the capacity
clock}\label{hitting-convergence-and-the-capacity-clock}

The finite and whole-space natural-parametrization limits of
Hernández-Torres, Li and Shiraishi
\href{https://arxiv.org/pdf/2403.07256}{Theorems 1.7--1.8} give a
Skorokhod coupling with uniform convergence and lifetimes in the ball,
and locally uniform convergence in the whole space. The last exit
segment in the ball may be truncated at the sphere. Cai, Croydon, Li and
Shiraishi \href{https://arxiv.org/pdf/2612.24071}{Theorem B, Lemmas 2.6
and 7.1} give a simple, proper, locally nonpolar limit carried by a
Brownian range; in particular it is Lebesgue-null and avoids each
deterministic point other than zero almost surely. A compact subarc away
from both endpoints contains a neighborhood in the relative curve
topology. Consequently every nontrivial interior increment contains a
nonpolar compact portion. The continuum capacity is strictly increasing:
equality for nested prefixes would force equality of equilibrium
potentials by the energy identity in Section 2, contradicting the
strictly positive escape probability on that new nonpolar portion.
Continuity before exit follows by subadditivity and the vanishing
capacity of a ball around a small new piece. In the whole space dilation
invariance (by the full lattice scaling limit) and positive capacity
imply infinite total capacity.

There are two further inputs for the full lattice trace. Cai, Croydon,
Li and Shiraishi
\href{https://arxiv.org/pdf/2612.24071\#page=38}{Theorem 5.11} gives the
following uniform-in-start local hittability event for the unit ball:
for each sufficiently small fixed \(\epsilon\), then for all
sufficiently fine meshes, except on an event of probability
\(O(\epsilon^p)\), every test-walk starting vertex within \(\epsilon^2\)
of the path hits it before moving \(\sqrt\epsilon\) with conditional
probability at least \(1-\epsilon^\chi\). Here \(p>0\) is fixed and
\(\chi>0\) may depend on \(p\). Cai, Li, Shiraishi and Xia
\href{https://arxiv.org/pdf/2610.32821\#page=12}{Theorem 3.4} gives
tightness of \(\sup_{\delta\le s\le1}s^d N_s\) for each \(\beta<d<2\),
where \(N_s\) counts boxes hitting the interpolated trace. The
first-scale event transfers by dilation to larger balls. In the whole
space these estimates transfer locally from a ball of radius \(A\) by
the discrete finite/infinite comparison cited in the proof of CCLS Lemma
7.1: couple the prefixes through scale \(S\) with error \(O(S/A)\), and
pay \(O(L/S)\) to exclude either trace returning to the enlarged
observation ball of radius \(L\) after that scale. The return bound
applies using the first exit of the underlying walk, which occurs no
later than the chronological time of the retained exit vertex. Send
\(S\), then \(A\), to infinity for fixed \(L\). On the good comparison
event, both the neighborhood test and the box counts are determined by
the common full traces within the enlargement. These inputs are used in
probability only.

For clarity, fix a natural-time cut at an interior point of the limit
path (use a fixed fraction of total natural lifetime in the ball), or
use the full trace in the ball. For a deterministic \(x\ne0\) and any
approximants \(x_\delta\to x\), couple an independent probe walk from
\(x_\delta\) with a Brownian motion from \(x\). Couple the probe
independently of the joint curve coupling. The walk time step is
\(a=\delta^2/3\). For the ball its exit time converges by regularity of
the sphere and immediate exterior crossing. In the whole space, the
probability that the probe visits a fixed ball of radius \(L\) after
walk time \(H\) is \(O((L+\delta)/\sqrt H)\), uniformly for fine meshes
and fixed initial point: apply the Green upper bound for hitting the
ball at the position at time \(H\), and split the Gaussian heat-kernel
estimate into distances below and above \(\sqrt H\). The Brownian
analogue is identical. Truncate at a large time and let the time tend to
infinity after the small-mesh argument.

On compact time intervals, no spurious lattice contact is possible a
fixed positive time before the first Brownian contact, by uniform
convergence of the probes and of the cut prefixes. The same argument
excludes hits on the event of no Brownian contact, up to exit or the
time cutoff. For a hit, the first Brownian contact is not an endpoint of
the cut: conditional on the whole independent arc each such point is
polar. It is thus an interior point of the prefix, separated by positive
distance from the closed later trace. In the whole space, to transfer
this separation to the lattice tails, choose a large scale \(S\) so that
the probability of return to the test window from the first retained
exit of \(S\) is small, and then a deterministic natural time by which
the limiting path has crossed \(S\) with high probability. Uniform
convergence up to that time controls the intervening suffix.

Here is the stopping-time detail for no missed hits and for convergence
of the hitting positions. Cover possible first contacts by a countable
collection of rational inner and outer ball pairs and rational time
windows. The contact is in the interior of the inner ball and in the
interior of its time window. The larger ball is inside the domain,
disjoint from the later trace, and can be chosen with arbitrarily small
diameter; the rational window can be arbitrarily short. In the
full-trace ball case no suffix exclusion is needed. First take a finite
subcollection covering all but an arbitrarily small probability of
contacts subject to the spatial and time cutoffs. For small fixed
\(\epsilon\), then fine lattice, each associated Brownian contact forces
the lattice probe to approach within \(\epsilon^2\) of the whole lattice
path inside its inner ball during its time window. Conditional on the
lattice path, stop the probe at its first such approach for the
specified ball and window, whether or not the corresponding
Brownian-contact event occurs. The stopping test is now purely discrete
and adapted. On the high-probability hittability event, the probability
of a failure to hit before leaving the ball of radius \(\sqrt\epsilon\)
about the approach vertex is at most \(\epsilon^\chi\). For small
\(\epsilon\) this testing ball remains in the outer ball, where any
contacted vertex belongs to the desired prefix. The mean scaled exit
time from the testing ball is \(O(\epsilon+\delta^2)\) by the martingale
for squared displacement; thus the successful hit occurs within a
vanishing additional time in probability. The finite union bound and
then exhaustion of the contact cover prove convergence in probability of
the hit indicator and, on the hit event, of the hit time and position.
No Markov property at the limiting contact or at the curve's
natural-time cut has been used.

The convergence just proved implies convergence in probability of
\(h^\delta\), and of \(R^\delta\) by the strong Markov representation.
Use the classical free lattice Green asymptotic away from the pole; the
killed version follows by subtracting the expectation of free Green at
exit, using convergence of probe exit times. These estimates are uniform
for starting points away from the pole, including convergence to zero at
sphere points for the killed Green, by immediate boundary crossing;
sequential compactness gives uniformity on bounded sets. Truncate on
events where the complete trace stays at a positive distance from \(x\)
so that all hit rewards are uniformly bounded, and then remove the
truncation. Conditional averaging over the probe is justified by bounded
convergence on these truncations. These statements hold for every
sequence \(x_\delta\to x\) and also for the full ball trace (only
interior vertices are killed).

At a preterminal cut choose a smooth compactly supported test \(\phi\)
identically one on a neighborhood of the limit prefix, by a countable
deterministic cutoff exhaustion on events of compact containment. With
high probability it is then one on the lattice prefix. Discrete
summation by parts gives \[
C^\delta=\sum_z\delta^3(1-h^\delta(z))\,\frac{(I-P_{\rm rw})\phi(z)}a
\ \longrightarrow\ \int(1-h)(-\Delta\phi/2)=\operatorname{cap}_D(K).
\] Here \(P_{\rm rw}\) is the un-killed nearest-neighbor averaging
operator acting on the compactly supported test, not the energy
projection of Section 2. The limit follows from Taylor expansion and
bounded convergence in probability of the spatially piecewise-constant
potentials. Countably many dense cuts, continuity and strict
monotonicity of the continuum clock give convergence of inverse clocks
and of the stopped step paths on bounded capacity intervals. For the
ball, the next section gives convergence of the terminal times. This and
the small diameter of the final natural-time tail justify the same
assertion through and after absorption. Monotonicity of \(h^\delta\) and
\(R^\delta\) and continuity of their limits at the fixed probe give
uniform convergence over bounded capacity intervals; the full-trace
probe yields the terminal values. Step interpolation errors of the
latter two processes are bounded by their largest jumps, which tend to
zero by the same monotone squeeze.

\subsection{Finite absorption and convergence of the entire ball
clock}\label{finite-absorption-and-convergence-of-the-entire-ball-clock}

We prove estimates for the underlying Brownian or lattice walk stopped
on exiting the ball, whose trace contains the loop-erased trace (for the
continuum use Brownian recovery, or CCLS Proposition 3.3). Put
\(d(x)=1-|x|\). For a dyadic shell \(r\le d(x)\le2r\), choose a
bounded-overlap cover by balls of radius \(c r\) centered inside the
shell, \(c\) a small fixed constant. A geometric packing ensures that
each ball of radius \(M r\) meets at most a fixed number of covering
balls, uniformly in \(r\). Track successive entrances of the test path
to the widened shell \(r/2\le d\le3r\); from each entrance point \(y\),
run until leaving \(B(y,M r)\) or exiting the unit ball, and then wait
for the next entrance if necessary. Each running segment visits only a
bounded number of covering balls, and there are no such visits between
segments. At each entrance, the conditional probability of exiting the
unit ball before leaving \(B(y,M r)\) is at least a fixed \(p>0\). For
Brownian motion this follows by scaling and crossing the supporting
tangent plane in a bounded ball. For lattice walks with \(r/\delta\)
large, it follows by the invariance principle on the \(r\) scale: use
one of the six signed coordinate directions with outward component at
least \(1/\sqrt3\), and a fixed small tube reaching beyond the tangent
plane while staying in \(B(y,Mr)\). For bounded \(r/\delta\), force a
bounded number of consecutive steps in that same coordinate direction.
This proves the uniform bound in all cases, with \(M\) fixed
sufficiently large. By the strong Markov property the number \(N_r\) of
covering balls visited has a uniform geometric upper tail.

Each covering ball has relative capacity at most \(C r\) using a smooth
cutoff in its double, in both settings when \(r\) is larger than a fixed
multiple of \(\delta\): the continuum energy is \(O(r)\) and the
discrete energy is bounded by a constant times \(\delta^3/a\) times
\(O((r/\delta)^3)\) squared gradients of size \(O(\delta^2/r^2)\). The
remaining lattice layer of thickness \(O(\delta)\) is treated at scale
\(\delta\) with a fixed enlargement of \(M\); each running segment sees
only \(O(1)\) vertices, each of capacity at most \(3\delta\). Thus the
capacity of the part of the trace at depth at most \(\eta\) is bounded
by \(C\) times a sum of \(rN_r\) over dyadic \(r=O(\eta)\), and a final
\(O(\delta)N_\delta\) lattice term. In particular its expected capacity
is \(O(\eta+\delta)\) (with \(\delta=0\) for Brownian motion). Here
capacity of a noncompact interior subset means the supremum over compact
subsets. Subadditivity bounds every finite prefix by the same countable
covering sum.

In the continuum the uniform exponential moment of \(N_r\) and Jensen's
inequality give a uniform exponential moment for the boundary-layer
capacity divided by \(\eta\). The interior is contained in
\(\overline B(0,1-\eta)\), whose relative capacity is
\(2\pi(1-\eta)/\eta\) by the radial equilibrium potential. Taking
\(\eta\) dyadic comparable to a sufficiently large constant divided by
\(s\) gives \(\mathbb P(T>s)\le C e^{-cs^2}\) for large \(s\). In
particular absorption occurs at finite capacity time. For convergence of
entire lattice lifetimes, first fix \(\eta\), then choose a natural-time
fraction sufficiently near one that the limiting tail lies at depth less
than \(\eta/2\) with probability arbitrarily close to one. The coupled
lattice tail then lies in the \(\eta\) band. Subadditivity and the
expectation estimate bound its contribution to the lifetime in
probability, uniformly for fine lattices. The preterminal cut capacities
converge as above. Let \(\eta\) tend to zero. Compactness of the natural
path and uniqueness of the boundary endpoint ensure that the union of
preterminal prefixes exhausts all compact interior subarcs, as required
for this convergence. \# Why there is no rank defect in the lattice
limit

Fix \(x\ne0\), choose a nearest lattice vertex \(x_\delta\), and extend
\(r_i(x_\delta)\) constantly on each capacity interval, zero after
termination. The initial means \(g_0(0,x_\delta)\) are bounded. By (I),
the maximum inequality and the upcrossing inequality for nonnegative
supermartingales give tight suprema and tight numbers of crossings of
each rational interval \([p,q]\), \(0<p<q\), uniformly in the mesh.
These bounds survive increasing changes of clock. Thus the functions
\(r^\delta\) are tight in the \textbf{strong} \(L^2[0,H]\) topology.
Indeed first bound the supremum by \(A\) with large probability. At any
fixed rational mesh \(\epsilon>0\), keep the previous value until a
change of at least \(3\epsilon\). Each change crosses some whole
rational grid interval; downcrossings differ from upcrossings by at most
one for each such interval. With high probability this step
approximation has a bounded number of changes and uniform error at most
\(3\epsilon\). Bounded step functions with boundedly many pieces are
precompact in \(L^2\). Apply this construction at all dyadic error
scales with summable exceptional probabilities to obtain total
boundedness on a single high-probability set.

By (H) the linearly interpolated escape and diagonal functions are
exactly \(1-\int r^\delta\) and \(\int (r^\delta)^2\). Strong \(L^2\)
convergence passes both identities. Every joint subsequential limit with
the curve and its potentials thus satisfies (A), with the \(L^2\)
component uniquely specified by \(-\dot h\). In the coupling above this
implies convergence in probability in \(L^2\) (apply joint tightness
also to the prescribed limiting potentials; all cluster laws are on the
graph with the same derivative). Fubini gives (A) on a pathwise
full-measure spatial set. This is the step for which weak convergence of
capacity increments alone would not suffice.

\section{Passing the true martingales without a pointwise integrability
assumption}\label{passing-the-true-martingales-without-a-pointwise-integrability-assumption}

For a nonnegative continuous compactly supported spatial test \(f\), the
variables \(\sum_x \delta^3 f(x)Y_i(x)\) are conditional expectations of
\(a\sum_{k<\zeta}f(S_k)\) by (I). Their expected squared maxima are
uniformly bounded by Doob and the uniform second moment of the
occupation integral. The latter follows by ordering the two visit times
and using twice the uniform bound on expected occupation from every
starting point, from \(g_0(x,y)\le C/(|x-y|+\delta)\). Here and below
the squared moment bound may be taken as twice the square of that
uniform mean bound.

In the coupling, the time-space integrals of these tested step processes
converge in probability on compact time intervals to the integrals of
\(fY\). For \(h r\) this follows from LEB8 and
\(\int_0^H h^\delta r^\delta ds\le1\) pointwise, using piecewise
constant extension on spatial lattice cells, Fubini and bounded
convergence in probability. For \(R^\delta\), on a fixed compact window
we have

\[
0\le R^\delta(x)\le C/(\operatorname{dist}(x,K^\delta_{\rm full})+\delta).
\]

This follows from the hitting representation and the full-space Green
bound. The volume in the window within distance \(s\ge\delta\) of the
trace is at most a tight random constant times \(s^{3-d}\) by LEB7.
Summing dyadic layers below radius \(\epsilon\) therefore gives integral
at most a tight constant times \(\epsilon^{2-d}\) (enlarge the window
slightly). Truncation and pointwise convergence now suffice, including
for the limit by Fatou. Thus the tested time integrals converge also in
\(L^1\) by the squared maximal bound; no assertion of a uniform second
moment at a single observation point is needed.

For each deterministic capacity time \(t\) the index with
\(C_i\le t<C_{i+1}\), or the exit index after termination, is a stopping
time in the revealed-vertex filtration: the next capacity is known at
index \(i\). Optional sampling is valid for the tested martingale by the
maximal bound. Take a bounded continuous cylinder function of the
revealed step path at finitely many deterministic times through \(b\);
the expectation of its product with the tested process is constant for
later times. Integrate against time functions supported after \(b\) and
pass to the limit by the preceding convergence. For the constant
cylinder the expectation is \(\int f(x)G(0,x)dx\) by lattice Green
convergence, the integrable singularity at zero being harmless.

Take countable determining spatial tests, rational \(b\) and observation
times, a countable determining algebra of continuous bounded cylinders
and rational time intervals. Disintegrating first in space and then in
time shows for almost all fixed \(x\) that \(E Y_t(x)=G(0,x)\) for a
full set of times, and \(E[\psi Y_t(x)]\) is constant there for \(t>b\)
for every such cylinder \(\psi\). On this full set, \(Y\) is adapted by
backward differentiation. For two good times \(s<t\), cylinders through
rational times strictly below \(s\) generate the raw filtration at \(s\)
by continuity of paths, proving the martingale relation on good times.
On each bounded interval choose a later good time \(H'\): the
right-continuous regularization is the conditional expectation of
\(Y_{H'}\) given the usual augmented filtration. It agrees with the raw
conditional expectations almost everywhere in time: for bounded
truncations of \(Y_{H'}\), discrepancies with the right-limit filtration
can occur only at jumps of the monotone expected squared conditional
prediction, hence at most countably many times. Then pass in \(L^1\).
These versions agree on overlaps. The right average at time zero equals
\(G(0,x)\) pathwise: \(1-h_t(x)=G\mu_t(x)\), \(\mu_t\) has mass \(t\)
carried near 0, and \(R_t(x)\to0\). Averaging \(h r\) gives the same
limit since \(h_t\to1\). This proves (B) including its deterministic
initial value, completing existence.

\section{Scope and external inputs}\label{scope-and-external-inputs}

The paper uses the lattice hittability, box-counting, path-convergence,
and terminal Brownian recovery theorems cited above as established
inputs, not as new results. It neither constructs loop erasure as a
measurable pathwise map of a given Brownian trajectory nor assumes or
proves a single tip ratio along arbitrary ambient approaches. The
martingale condition in the ball includes the absorbing extension.
General domains and non-unit loop intensities are not covered. Novelty
outside the cited immediate antecedents has not been certified.

AI tools used: ChatGPT

\end{document}